\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\F}{\mathfrak F}
\newcommand{\G}{\mathfrak G}
\newcommand{\HH}{\mathfrak H}
\newcommand{\Fit}{\operatorname{Fit}}
\newcommand{\lFit}{\operatorname{lFit}}
\newcommand{\sn}{\mathrel{\lhd\lhd}}

\title[Saturated Fitting classes]{Every nonempty soluble saturated Fitting class is local}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We give an affirmative answer to Problem 14.30 of the Kourovka Notebook, posed by N.~T.~Vorob'ev. Every nonempty soluble Fitting class that is saturated with respect to the Frattini dual for local Fitting generation is local. The proof uses a wreath product to construct a normal subgroup $B$ of prime index in a group $K$ such that $S\cap B$ and $S$ generate the same local Fitting class for every subnormal subgroup $S$ of $K$. The answer has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

All groups in this paper are finite. A \emph{Fitting class} is a class of groups closed under isomorphisms and normal subgroups, with the further property that if two normal subgroups of a group belong to the class, so does their product. It is \emph{soluble} if all its members are soluble. Problem 14.30 of the Kourovka Notebook~\cite[p.~78]{Kou}, posed by N.~T.~Vorob'ev, reads as follows.
\begin{quote}
\let\frak\mathfrak
Let ${\rm lFit}{\frak X}$ be the local Fitting
class generated by a set of groups ${\frak X}$ and let $\Psi (G)$
be the smallest normal subgroup of a finite group $G$ such that
${\rm lFit}(\Psi (G)\cap M)={\rm lFit}M$ for every
$M\mbox{$\lhd\lhd$}\,G$ (K.\,Doerk, P.\,Hauck, {\it Arch. Math.},
\textbf{35}, no.\,3 (1980), 218--227). We say that a Fitting class
${\frak F}$ is {\it saturated\/} if $\Psi (G)\in {\frak F}$
implies that $G\in {\frak F}$. Is it true that every non-empty
soluble saturated Fitting class is local?
\end{quote}
We take $M\sn G$ to mean that $M$ is subnormal in $G$, allowing $M=G$. We use local Fitting classes of finite groups, and saturation in the question means that the implication holds for every finite $G$. Taking $M=G$ gives $\lFit(\Psi(G))=\lFit(G)$, so every local Fitting class is saturated. We prove the converse for nonempty soluble Fitting classes, even if the implication is assumed only for soluble $G$.

\begin{theorem}\label{thm:main}
Let $\F$ be a nonempty soluble Fitting class. If $\Psi(G)\in\F$ implies $G\in\F$ for every soluble group $G$, then $\F=\lFit(\F)$.
\end{theorem}

\subsection*{Background}
The subgroup $\Psi(G)$ is the Frattini dual of Doerk and Hauck~\cite{DH} for the closure operation $\lFit$. See Doerk and Hawkes~\cite[Chapter~XI, Definitions~6.1 and~6.10]{DHa} for the general construction. We use the local definition in the Notebook~\cite[Archive 11.24, p.~265]{Kou}. Skiba and N.~N.~Vorob'ev~\cite[p.~138]{SV} give it in terms of residuals and trace it to B.~Hartley and P.~D'Arcy.

N.~T.~Vorob'ev~\cite{V92} proved that every nonempty soluble Fitting class closed under taking subgroups is local.

Yang, Zhao and N.~T.~Vorob'ev~\cite[Definition~1.3 and Corollary~1.1]{YZV} characterize when a soluble local Fitting class is a formation. Their closure operation takes the intersection of all local Fitting classes that contain the given groups and are also formations. Their proof uses a cyclic subgroup of order $p^2$ in the wreath product $C_p\wr C_p$~\cite[pp.~927--928]{YZV}. In Lemma~\ref{lem:root} we use a related construction to take a $q$th root of a diagonal element. Their Corollary~1.2 is the analogue of the statement in the question for the operation that generates totally local Fitting classes.

\subsection*{Outline}
Suppose $G$ has least order in $\lFit(\F)\setminus\F$. It has a unique maximal normal subgroup $M$, of prime index $q$. In Lemma~\ref{lem:list} we show that the value at $q$ of the local definition in Lemma~\ref{lem:generate} is determined by members of $\F$ with this same property. This is related to the fact that every nontrivial finite group is generated by its subnormal subgroups with a unique maximal normal subgroup~\cite[Theorem~A.14.16(a)]{DHa}.

From these members of $\F$ we construct a group $Y$ and two normal subgroups $K_0,K_1$ of $Y\times G$ with product $Y\times G$. Their intersection $B$ belongs to $\F$. For each $K_i$ we use $q$th powers of elements outside $B$ to show that $\Psi(K_i)\le B$. Saturation then puts both $K_i$ in $\F$, and it follows that $G\in\F$.

\section{Local generation}\label{sec:local}

Subnormality $S\sn X$ means that there is a chain $S=S_0\trianglelefteq S_1\trianglelefteq\cdots\trianglelefteq S_d=X$. Intersecting the chain with $B\le X$ gives $S\cap B\sn B$. A Fitting class is closed under subnormal subgroups by induction down the chain, and under finite nonempty direct products since the factors are normal. A nonempty Fitting class contains $1$. We write $\Fit(\mathcal X)$ for the intersection of all Fitting classes containing $\mathcal X$, and omit braces for a single group or a list of groups.

Let $\pi(X)$ be the set of prime divisors of $|X|$ and put $\pi(\mathcal X)=\bigcup_{X\in\mathcal X}\pi(X)$. For a set $\sigma$ of primes let $\G_\sigma$ consist of the groups $X$ with $\pi(X)\subseteq\sigma$. This is a Fitting class by the order formula for a product of normal subgroups. We abbreviate $\{r\}$ to $r$ and denote its complement by $r'$.

For a nonempty Fitting class $\HH$, the product of all normal $\HH$-subgroups of $X$ is its largest normal $\HH$-subgroup, the \emph{radical} $X_{\HH}$. For another Fitting class $\mathfrak K$, the Fitting product $\HH\mathfrak K$ consists of the groups $X$ with $X/X_{\HH}\in\mathfrak K$.

A Fitting class is \emph{local} if for some set $\sigma$ of primes and nonempty Fitting classes $f(r)$ for $r\in\sigma$ it is
\begin{equation}\label{eq:local}
 \G_\sigma\cap\bigcap_{r\in\sigma}\bigl(f(r)\G_r\bigr)\G_{r'}.
\end{equation}
Here $\G_r$ is the class of $r$-groups. For $\sigma=\varnothing$ the class in~\eqref{eq:local} is $\{1\}$.

Write $O^\sigma(X)$ for the least normal subgroup of $X$ with quotient in $\G_\sigma$. It exists because the quotient by the intersection of all such normal subgroups embeds in the product of the quotients. Put
\[
 T_r(X)=O^r(O^{r'}(X)).
\]

\begin{lemma}\label{lem:residual}
Let $\sigma$ be a set of primes and $r$ a prime. For $R=O^\sigma$ or $R=T_r$, the subgroup $R(X)$ is characteristic in $X$, and $R(V)\le R(X)$ for $V\le X$. If $X=HJ$ with $H,J\trianglelefteq X$, then
\[
 R(X)=R(H)R(J).
\]
If $N\trianglelefteq X$ and $X/N\in\G_\sigma$, then $O^\sigma(N)=O^\sigma(X)$. For any nonempty Fitting class $\HH$, the class $\HH\G_\sigma$ is a Fitting class, and
\[
 X\in\HH\G_\sigma\quad\Longleftrightarrow\quad O^\sigma(X)\in\HH.
\]
\end{lemma}
\begin{proof}
First let $R=O^\sigma$. Its definition is invariant under automorphisms. The group $V/(V\cap R(X))$ embeds in $X/R(X)$, which gives $R(V)\le R(X)$. If $N\trianglelefteq X$ and $X/N\in\G_\sigma$, then $R(N)$ is normal in $X$ and $X/R(N)$ is a $\sigma$-group, since $N/R(N)$ and $X/N$ are. Hence also $R(X)\le R(N)$.

If $X=HJ$ as above, $R(H)$ and $R(J)$ are characteristic in $H$ and $J$ respectively, so both are normal in $X$. Modulo their product the images of $H$ and $J$ are normal $\sigma$-groups. Their product is a $\sigma$-group, so $R(X)\le R(H)R(J)$. The reverse inclusion follows from the subgroup assertion.

The characteristic subgroup and inclusion assertions pass to $T_r$ by composition. So does the product formula, since $O^{r'}(H)$ and $O^{r'}(J)$ are normal in their product $O^{r'}(X)$ and we can apply the formula for $O^r$ to this product.

Finally $X/X_{\HH}\in\G_\sigma$ means $O^\sigma(X)\le X_{\HH}$. This is equivalent to $O^\sigma(X)\in\HH$, since $O^\sigma(X)$ is normal in $X$ and hence in $X_{\HH}$ when contained in it. If $V\trianglelefteq X$, then $O^\sigma(V)$ is normal in $X$ and contained in $O^\sigma(X)$, so it is normal in $O^\sigma(X)$. This gives normal subgroup closure for $\HH\G_\sigma$, and the product formula gives normal product closure.
\end{proof}

\begin{lemma}\label{lem:generate}
For any nonempty collection $\mathcal X$, the least local Fitting class $\lFit(\mathcal X)$ containing $\mathcal X$ consists of the groups $X$ such that
\begin{equation}\label{eq:test}
 \pi(X)\subseteq\pi(\mathcal X),\qquad
 T_r(X)\in f_{\mathcal X}(r):=\Fit\{T_r(A):A\in\mathcal X\}
 \quad(r\in\pi(X)).
\end{equation}
\end{lemma}
\begin{proof}
Applying Lemma~\ref{lem:residual} twice gives
\[
 X\in\bigl(f(r)\G_r\bigr)\G_{r'}
 \quad\Longleftrightarrow\quad O^{r'}(X)\in f(r)\G_r
 \quad\Longleftrightarrow\quad T_r(X)\in f(r).
\]
Thus~\eqref{eq:local} is an intersection of Fitting classes. If $r\notin\pi(X)$, then $O^{r'}(X)=1$, so the condition at $r$ holds automatically. In particular the class in~\eqref{eq:local} has prime set $\sigma$, since it contains $C_r$, the cyclic group of order $r$, for each $r\in\sigma$.

It follows that~\eqref{eq:test} defines a local Fitting class containing $\mathcal X$. In any local class~\eqref{eq:local} containing $\mathcal X$ we have $\pi(\mathcal X)\subseteq\sigma$, and for every $r\in\pi(\mathcal X)$ the class $f(r)$ contains all $T_r(A)$ with $A\in\mathcal X$. Hence it contains $f_{\mathcal X}(r)$, proving minimality.
\end{proof}

For $N\trianglelefteq X$ and $S\sn X$ we have $\lFit(N\cap S)\subseteq\lFit(S)$ since $N\cap S\trianglelefteq S$. The subgroup $\Psi(X)$ is the least normal $N$ giving equality for every such $S$. Indeed, $X$ itself gives equality. If $N_1,N_2$ give equality, then $S\cap N_1\trianglelefteq S$, so $S\cap N_1\sn X$ and
\[
 \lFit(S\cap N_1\cap N_2)=\lFit(S\cap N_1)=\lFit(S).
\]
Since $X$ is finite, the intersection of all such normal subgroups is the least one.

\section{Generators at one prime}

Fix a prime $q$. We call a group \emph{single-headed} if it has a unique maximal proper normal subgroup. For such a group $A$ write $M_A$ for this subgroup. Every proper normal subgroup of $A$ lies in $M_A$. We use $q$-element to mean an element of $q$-power order. Under a surjection, any $q$-element lifts to a $q$-element. Indeed, a lift is the product of its $q$-part and its $q'$-part in the cyclic group it generates, and the latter maps to $1$.

Recall that every maximal subgroup of a $q$-group $Q$ is normal of index $q$. For $V<Q$, let $V$ act by left multiplication on the cosets $Q/V$. The number of fixed cosets is divisible by $q$, since $|Q:V|$ and the sizes of all nonsingleton orbits are divisible by $q$. A coset $aV$ is fixed if and only if $a^{-1}Va=V$, so $|N_Q(V):V|$ is divisible by $q$. Thus if $V$ is maximal, $N_Q(V)=Q$, and $Q/V$ has no nontrivial proper subgroup, so has order $q$.

\begin{lemma}\label{lem:action}
Let $A$ be single-headed with $|A:M_A|=q$, and put $U=O^q(A)$. For every $q$-element $z\in A\setminus M_A$ we have
\[
 T_q(A)=U,\qquad A=U\spn z,\qquad [U,z]=U.
\]
\end{lemma}
\begin{proof}
The normal closure of $z$ in $A$ is $A$, since no proper normal subgroup contains $z$. Since $z$ maps to $1$ in every $q'$-group quotient, $O^{q'}(A)=A$ and $T_q(A)=U$. Also $U\le M_A$ since $|A:M_A|=q$. Every maximal subgroup of the $q$-group $A/U$ is normal, so $M_A/U$ is its only maximal subgroup. Thus $zU$ generates $A/U$.

Write $u^v=v^{-1}uv$ and $[u,z]=u^{-1}u^z$. The subgroup $[U,z]$ generated by the $[u,z]$ for $u\in U$ lies in $U$ and is normalized by $z$. The identity $[uv,z]=[u,z]^v[v,z]$ shows that $U$ also normalizes it. Thus $[U,z]\trianglelefteq A$. In the quotient the image of $z$ is central and generates the quotient as a normal subgroup. Hence the quotient is a cyclic $q$-group, and $U\le [U,z]$.
\end{proof}

\begin{lemma}\label{lem:list}
Let $\F$ be a soluble Fitting class and $q\in\pi(\F)$. For every $U\in f_{\F}(q)$ there are single-headed groups $A_1,\ldots,A_m\in\F$, with $m\ge1$ and $|A_j:M_{A_j}|=q$ for all $j$, such that
\[
 U\in\Fit(U_1,\ldots,U_m),\qquad U_j=O^q(A_j).
\]
\end{lemma}
\begin{proof}
Let $\mathcal A$ consist of the single-headed members $A$ of $\F$ with $|A:M_A|=q$. A member $A$ of $\F$ of least order divisible by $q$ belongs to $\mathcal A$. Indeed, every proper normal subgroup of $A$ has order prime to $q$, so two such subgroups cannot have product $A$. Two distinct maximal normal subgroups would have that product. The simple quotient $A/M_A$ has prime order, since a nontrivial soluble simple group is abelian by its derived series and hence cyclic of prime order. That prime must be $q$.

Put $\HH=\Fit\{O^q(A):A\in\mathcal A\}$. We show by induction on $|X|$ that $T_q(X)\in\HH$ for $X\in\F$. This holds for $X=1$ since $\mathcal A$ is nonempty. If $X$ has two distinct maximal normal subgroups $H,J$, then $X=HJ$ and $T_q(X)=T_q(H)T_q(J)$ by Lemma~\ref{lem:residual}. Both factors belong to $\HH$ by induction and are normal in $X$, giving the assertion.

In the remaining case $X$ is single-headed, and $|X:M_X|$ is prime. If it is $q$, then $X\in\mathcal A$ and Lemma~\ref{lem:action} gives $T_q(X)=O^q(X)$. Otherwise $X/M_X$ is a $q'$-group, so $O^{q'}(X)=O^{q'}(M_X)$ by Lemma~\ref{lem:residual}. Thus $T_q(X)=T_q(M_X)$ and induction applies.

This proves $f_{\F}(q)\subseteq\HH$, and the reverse inclusion follows from Lemma~\ref{lem:action}. The union of the Fitting classes generated by finite nonempty lists of the indicated generators is a Fitting class. Indeed, any two members of the union lie in a common such class by combining their lists. The union therefore equals $\HH$. This argument allows $U=1$ and also allows all the $U_j$ to be trivial.
\end{proof}

\section{The auxiliary group and the proof of the theorem}

\begin{lemma}\label{lem:root}
Let $\F$ be a Fitting class and $q$ a prime. Let $A_1,\ldots,A_m\in\F$ be single-headed groups with $m\ge1$ and $|A_j:M_{A_j}|=q$. Put $U_j=O^q(A_j)$ and $D=(\prod_{j=1}^m U_j)^q$. There is a group $Y$ with normal subgroups $D\le Y_0$ such that $Y_0\in\F$, $|Y:Y_0|=q$ and $Y/D$ is a cyclic $q$-group. For every $q$-element $v\in Y\setminus Y_0$ we have
\begin{equation}\label{eq:power}
 v^q\ne1,\qquad [D,v^q]=D.
\end{equation}
\end{lemma}
\begin{proof}
Choose a $q$-element $x_j$ outside $M_{A_j}$ for each $j$ by lifting a generator of $A_j/M_{A_j}$. Set $A=\prod_j A_j$, $x=(x_1,\ldots,x_m)$ and $P=A^q$. Let $c$ have order $q$ and permute the $q$ copies of $A$ cyclically. In $P\rtimes\spn c$ put
\[
 y=(x,1,\ldots,1)c,\qquad Y=D\spn y,\qquad Y_0=D\spn{y^q}.
\]
The subgroup $D$ is normal in $P$ and invariant under $c$. In the product giving $y^q$ each of the $q$ positions receives $x$ once, so
\[
 y^q=(x,\ldots,x).
\]
Thus $y$ is a $q$-element outside $P$, and $Y/D$ is a nontrivial cyclic $q$-group with $Y_0/D$ its subgroup of index $q$. Also $D\le Y_0\le P$ and $P/D$ is abelian, since each $A_j/U_j$ is cyclic by Lemma~\ref{lem:action}. Hence $Y_0\trianglelefteq P$. As $P\in\F$, we have $Y_0\in\F$.

For $v$ as in the statement write $v\in Dy^e$ with $q\nmid e$. Then $v^q\in Dy^{eq}\subseteq P$. In each copy of $A_j$ in $P$ the coordinate $z$ of $v^q$ is a $q$-element in $U_jx_j^e$. It lies outside $M_{A_j}$ because $U_j\le M_{A_j}$ and $x_jM_{A_j}$ has order $q$. In particular $v^q\ne1$, since $m\ge1$. By Lemma~\ref{lem:action}, $[U_j,z]=U_j$. Taking commutators with elements supported in that coordinate gives the whole corresponding factor of $D$ in $[D,v^q]$. This holds in every coordinate, proving~\eqref{eq:power}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $\lFit(\F)\ne\F$ and choose $G$ of least order in $\lFit(\F)\setminus\F$. Then $G\ne1$, and all its proper normal subgroups belong to $\F$. Two distinct maximal normal subgroups would have product $G$, contrary to $G\notin\F$. So $G$ is single-headed. Write $M=M_G$.

Choose a prime $q$ dividing $|G:M|$. The subgroup $O^{q'}(G)$ cannot lie in $M$, since then $G/M$ would be a $q'$-group. Hence $O^{q'}(G)=G$. By Lemma~\ref{lem:generate} we have $q\in\pi(\F)$ and
\[
 U:=O^q(G)=T_q(G)\in f_{\F}(q)\subseteq\F.
\]
The inclusion holds since the generators $T_q(X)$ of $f_{\F}(q)$ are normal in members $X$ of $\F$. As $G\notin\F$, the subgroup $U$ is proper and hence lies in $M$. Thus $G/M$ is a simple $q$-group, so $|G:M|=q$.

Choose $A_j,U_j$ as in Lemma~\ref{lem:list}, so that $U\in\Fit(U_1,\ldots,U_m)$, and form $Y,Y_0,D$ as in Lemma~\ref{lem:root}. In $L=Y\times G$ put
\[
 B=Y_0\times M,\qquad K_i=B\spn{(y,g^i)}\quad(i=0,1),
\]
where $y\in Y\setminus Y_0$ and $g\in G\setminus M$. Then $B\trianglelefteq L$ and $B\in\F$. In $L/B\cong C_q\times C_q$ the images of $(y,1)$ and $(y,g)$ generate distinct subgroups of order $q$ and together generate $L/B$. Since $L/B$ is abelian, $K_0,K_1$ are normal in $L$, with intersection $B$ and product $L$. Both are soluble, since their derived subgroups lie in the soluble group $B$.

Fix either $K=K_i$. We claim that
\begin{equation}\label{eq:claim}
 \lFit(S\cap B)=\lFit(S)\qquad\text{for every }S\sn K.
\end{equation}
Put $S_0=S\cap B$ and suppose $S\not\le B$, since otherwise there is nothing to prove. Then $S_0\sn B$ by intersection, and $S_0\trianglelefteq S$ with $S/S_0\cong K/B$ of order $q$. Lift a generator of $S/S_0$ to a $q$-element $s\in S$ and write $w=s^q\in S_0$. For both choices of $K$, projection to $Y$ maps the generator $(y,g^i)B$ of $K/B$ to the generator $yY_0$ of $Y/Y_0$. Thus it induces an isomorphism, so the $Y$-component $v$ of $s$ lies outside $Y_0$. By~\eqref{eq:power}, $w$ is a nontrivial $q$-element and, identifying $D$ with $D\times1$, we have
\[
 \pi(S_0)=\pi(S),\qquad [D,w]=D.
\]
Indeed $q$ is the only prime that could have been lost on passing to $S_0$, and the $G$-component of $w$ centralizes $D$.

Let $H=O^{q'}(S_0)$. It contains $w$ because $S_0/H$ is a $q'$-group. Since $H$ is characteristic in $S_0$, we have a chain
\[
 H=H_0\trianglelefteq H_1\trianglelefteq\cdots\trianglelefteq H_d=B.
\]
We descend the chain starting with $D\le B$. If $D\le H_k$ and $k>0$, then $w\in H_{k-1}\trianglelefteq H_k$ gives $D=[D,w]\le H_{k-1}$. Thus $D\le H$. Since $A_j/U_j$ is a $q$-group, Lemma~\ref{lem:residual} gives $O^q(U_j)=O^q(A_j)=U_j$. Applying its product formula to the factors of $D$ gives
\[
 D=O^q(D)\le O^q(H)=T_q(S_0).
\]
As $D\trianglelefteq B$, it is normal in $T_q(S_0)$. Consequently $\Fit(T_q(S_0))$ contains $D$ and each of its direct factors $U_j$. It therefore contains $\Fit(U_1,\ldots,U_m)$, in particular $U$. By direct product closure,
\[
 D\times U\in\Fit(T_q(S_0)).
\]

The quotient $L/(D\times U)\cong(Y/D)\times(G/U)$ is a $q$-group, so $T_q(S)\le O^q(S)\le O^q(L)\le D\times U$. Moreover, $T_q(S)$ is characteristic in $S$ and $S\sn K\trianglelefteq L$. Intersecting a subnormal chain from $T_q(S)$ to $L$ with $D\times U$ shows that $T_q(S)\sn D\times U$. Therefore
\[
 T_q(S)\in\Fit(T_q(S_0)).
\]
For any prime $r\ne q$, the quotient $S/S_0$ is an $r'$-group. Thus $O^{r'}(S)=O^{r'}(S_0)$ by Lemma~\ref{lem:residual} and $T_r(S)=T_r(S_0)$. Since the prime sets agree, Lemma~\ref{lem:generate} gives $S\in\lFit(S_0)$, and $S_0\in\lFit(S)$ by normality. This proves~\eqref{eq:claim}.

It follows that $\Psi(K_i)\le B$ for $i=0,1$. Since $\Psi(K_i)$ is normal in $K_i$, it is normal in $B$ and belongs to $\F$. Saturation gives $K_0,K_1\in\F$, so their normal product $L$ belongs to $\F$. Its normal subgroup $1\times G$ gives $G\in\F$, a contradiction.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The answer to Problem 14.30 has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement concerns a nonempty class $\F$ of finite soluble groups that is closed under isomorphisms, normal subgroups and products of two normal subgroups. It assumes, as in the problem, that $\Psi(G)\in\F$ implies $G\in\F$ for every finite group~$G$, and it has no other hypotheses. It asserts that $\F=\lFit(\F)$, and that $\F$ is the class~\eqref{eq:local} with $\sigma=\pi(\F)$ and $f(r)=f_{\F}(r)$ as in Lemma~\ref{lem:generate}. The subgroup $\Psi(G)$ is defined there as the intersection of all normal subgroups $N$ of $G$ with $\lFit(N\cap S)=\lFit(S)$ for every $S\sn G$, and a separate lemma shows that it has this property itself. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It follows the same strategy as the proof given here but differs in some steps. For example, it replaces the list $A_1,\ldots,A_m$ of Lemma~\ref{lem:list} by a single group. Theorem~\ref{thm:main} assumes the implication only for soluble $G$. This stronger form has not been formalized, and neither has the remark in the introduction that every local Fitting class is saturated. The files are available at \url{https://coldharvest.io/run/169}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline of the proof: a counterexample of least order, the $q$th roots in a wreath product, and the group $K$ with its normal subgroup $B$.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run~\href{https://coldharvest.io/run/169}{169} of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft and also compared the formal statement with the problem.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We discuss the related work of Yang, Zhao and Vorob'ev~\cite{YZV} in the introduction. We know the definition of Doerk and Hauck~\cite{DH} from the account in Doerk and Hawkes~\cite[Chapter~XI, Section~6]{DHa} and the statement of the problem. We found no earlier answer to Problem 14.30 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}